\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{December 2026}
\hypersetup{pdftitle={Extremal numbers for the loose triangle with few apices},
pdfauthor={Bernardo Quintero},pdfsubject={Extremal hypergraphs, common links and finite fields}}
\newcommand{\ex}{\operatorname{ex}}
\title{\bfseries Extremal numbers for the loose triangle\\with few apices}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Adjoin each of $t$ new vertices separately to the three edges of the
four-uniform loose triangle. The resulting extremal number has order
$n^4$ for two apices and $n^{9/2}$ for three. For seven or more apices
we obtain the order $t^{1/3}n^{14/3}$ uniformly up to $t=n$, reducing
the previous sufficient threshold from $3376$ to $7$. The upper
bounds for small $t$ come from weighting common links by reciprocal
degrees. For the lower bounds we place five vertex classes on a cycle
and use the two neighbours of the apex class to distinguish the
edges of the triangle.
\end{abstract}

\section{How many apices change the exponent?}

Adding a second apex to a four-uniform loose triangle leaves the
extremal exponent unchanged. Adding a third raises it by one half.
We prove these assertions and locate the onset of the eventual exponent within
four consecutive integers.

Let $F$ have three vertices $x,y,z$ and three disjoint pairs $P,Q,R$ of
additional vertices. Its edges are
\[
  \{x,y\}\cup P,\qquad \{y,z\}\cup Q,\qquad \{z,x\}\cup R .
\]
We call $x,y,z$ the centres and the three edges the rows.
For a set $A$ of $t$ new vertices, called apices, let $F(t)$ have
edges $e\cup\{a\}$ for $e\in F$ and $a\in A$.
All hypergraphs are finite and simple. We write $\ex(n,H)$ for
the maximum number of edges in an $H$-free hypergraph on $n$
vertices of the same uniformity as $H$. Copies are injective
and need not be induced. There is no partiteness restriction on
the host.

\begin{theorem}\label{thm:small}
As $n\to\infty$,
\[
  \ex(n,F(1))=\Theta(n^4),\qquad
  \ex(n,F(2))=\Theta(n^4),\qquad
  \ex(n,F(3))=\Theta(n^{9/2}).
\]
\end{theorem}

\begin{theorem}\label{thm:main}
For all integers $7\le t\le n$,
\[
   \frac{t^{1/3}n^{14/3}}{48000}
     \ \le\ \ex(n,F(t))\
     \le\ \frac{(t-1)^{1/3}n^{14/3}+84n^4}{120}.
\]
\end{theorem}

The upper bound in Theorem~\ref{thm:main} holds for all $t\ge1$
by~\cite[Theorem~1]{Q}. This triangle arose there as a counterexample
to the prediction that its Sidorenko exponent would give the extremal
exponent $33/7$ after adjoining sufficiently many apices.
Theorem~1.3 of Chen, Liu, Yang and Ye~\cite{CLYY} gives the lower
exponent $14/3$ for sufficiently large fixed $t$. The earlier
explicit construction in~\cite{Q} gives the lower bound displayed
above for $3376\le t\le n$.

Since $\ex(n,F(t))$ is nondecreasing in $t$, the least fixed $t$ for
which it has order $n^{14/3}$ belongs to $\{4,5,6,7\}$. For $4\le t\le6$
our bounds leave a gap between $n^{9/2}$ and $n^{14/3}$.

\paragraph{Previous bounds for few apices.}
Frankl and F\"uredi~\cite[Theorem~3.3 and \S14]{FF} proved that
$\ex(n,F)=\binom{n-1}{3}$ for large $n$. For one apex and all sufficiently large $n$,
applying their result to every vertex link gives $5\ex(n,F(1))\le n\binom{n-2}3$.
For fixed $t\ge2$, Geneson's general bound~\cite[Theorem~2.6]{Geneson}
gives $O_t(n^{5-1/t})$. Thus for $t=2,3$ the respective upper exponents
from this argument are $9/2$ and $14/3$.

There is a related problem in which the rows are pairwise disjoint.
Brada\v{c}, Gishboliner, Janzer and Sudakov~\cite[Theorem~1.1]{BGJS}
obtained the exponent $5-1/(t-1)$ as an upper bound in that setting.
Ma and Yang~\cite[Theorem~1.1]{MY} lowered it further in odd
uniformity for $t\ge3$. The distinction matters here. Two edges of
$F(t)$ can meet in a centre and an apex, whereas two distinct edges
built from disjoint rows meet in zero, one or four vertices. In
particular, the improvement of Ma and Yang below $9/2$ for three
apices cannot extend to these overlapping rows.

\paragraph{Proof outline.}
In Section~\ref{sec:weighted} we cover each common link by triples
and distribute a unit of weight over the extensions of each triple.
This gives the small-apex upper bounds. Section~\ref{sec:small}
gives the matching constructions. For three apices we use a conic
over a finite field. To reach the larger exponent, we replace the
conic by a surface whose intersections with affine subspaces are
controlled in Section~\ref{sec:surface}. Sections~\ref{sec:proj}
and~\ref{sec:large} turn this bound into a construction that works
whichever of the five parts supplies the apices.

\section{Common links with a small triple cover}\label{sec:weighted}

For a $5$-graph $G$ on $n$ vertices, let $N(R)$ denote the set of
vertices completing a four-set $R$ to an edge of $G$ and set
$d(R)=|N(R)|$. For each edge $e$ put
\[
                  D(e)=\max_{v\in e}d(e\setminus\{v\}) .
\]
If $G$ avoids $F(t)$, the common link
$H_A=\{R:A\subseteq N(R)\}$ of any $t$-set $A$ is an $F$-free
$4$-graph. Bounding the number of edges of each $H_A$ would treat
every completion in the same way. We can save a power by giving less
weight to an edge when one of its four-sets has many completions.
The following cover explains why this weight works.

\begin{lemma}\label{lem:cover}
Every $F$-free $4$-graph $H$ on $n$ vertices admits a family of at most
$5\binom n2$ triples such that every edge contains a member of the family.
\end{lemma}

\begin{proof}
Call a pair $P$ light if there is a set of at most five vertices
outside $P$ meeting every edge containing $P$. Choose such a set
$W_P$ for each light pair. If a triple of vertices $x,y,z$ has no
light pair, extend $xy$ to an edge avoiding $z$. Next extend $xz$
avoiding $y$ and the two new vertices. Finally extend $yz$ avoiding
$x$ and the four new vertices. This gives $F$. Hence every triple,
and in particular every edge, contains a light pair. Use the triples
$P\cup\{w\}$ for all light $P$ and $w\in W_P$.
\end{proof}

\begin{theorem}\label{thm:weight}
Let $t\ge1$ be an integer. Every $F(t)$-free $5$-graph $G$ on $n$ vertices satisfies
\[
 \sum_{e\in G}\frac{1}{D(e)}
       \sum_{a\in e}\binom{d(e\setminus\{a\})-1}{t-1}
               \ \le\ 5t\binom nt\binom n2 .
\]
\end{theorem}

\begin{proof}
Fix a $t$-set $A$ and a vertex $a\in A$. Give each $R\in H_A$
weight $1/D(R\cup\{a\})$. Use the cover from Lemma~\ref{lem:cover}.
A triple $T$ in this cover contributes nothing if no member of $H_A$
contains it. Otherwise $a\notin T$, and every such member has the
form $T\cup\{b\}$ with $b\in N(T\cup\{a\})$. Each choice of $b$
contributes at most $1/d(T\cup\{a\})$, since deleting $b$ leaves
that very four-set. Thus each triple accounts for weight at
most one, giving
\[
              \sum_{R\in H_A}\frac{1}{D(R\cup\{a\})}
                   \le 5\binom n2.
\]
Sum over $A$ and $a$. An edge $e$ with a marked $a\in e$ occurs
once for each choice of $t-1$ further vertices of
$N(e\setminus\{a\})\setminus\{a\}$. This is the claimed sum.
\end{proof}

\begin{corollary}\label{cor:small}
For each $n\ge1$, put $B_j=\binom nj$. Then
\[
 \ex(n,F(2))\le 10B_2^2+B_4/5 .
\]
If $m=\ex(n,F(3))$, then
\[
                 5m^2\le B_4(3m+30B_2 B_3).
\]
In particular the respective upper bounds are $O(n^4)$ and
$O(n^{9/2})$.
\end{corollary}

\begin{proof}
Take an extremal $G$ and write $m=|G|$. We can assume $m>0$.
For each edge keep just one summand attaining $D(e)$ in
Theorem~\ref{thm:weight}. When $t=2$ the resulting weight is
$1-1/D(e)$. Moreover
\[
   5\sum_{e\in G}\frac{1}{D(e)}
      \le\sum_{e\in G}\sum_{a\in e}\frac{1}{d(e\setminus\{a\})}
      =|\{R:d(R)>0\}|\le B_4 .
\]
This proves the first bound. For $t=3$ the weight is
$\binom{D(e)-1}{2}/D(e)\ge (D(e)-3)/2$. Thus
$\sum_e D(e)\le 3m+30 B_2 B_3$. Apply Cauchy--Schwarz to
$m=\sum_e\sqrt{D(e)}/\sqrt{D(e)}$ and use the preceding bound
on the reciprocal sum.
\end{proof}

The same argument gives an elementary bound for any number of
apices. We include the short proof to explain why its exponent meets
the upper bound of~\cite{Q} precisely at $t=4$.

\begin{corollary}
For each fixed integer $t\ge3$, as $n\to\infty$,
$\ex(n,F(t))=O_t(n^{5-1/(t-1)})$.
\end{corollary}

\begin{proof}
Write $m=|G|$ for the size of an $F(t)$-free $5$-graph. We may
assume $m>4tn^4$. Put $x=m/(2n^4)$. By the reciprocal sum above,
fewer than $m/2$ edges have $D(e)<x$. For the others $D=D(e)\ge
x>2t$, so
\[
  \frac1D\binom{D-1}{t-1}
    \ge \frac{D^{t-2}}{2^{t-1}(t-1)!}
    \ge \frac{x^{t-2}}{2^{t-1}(t-1)!}.
\]
Theorem~\ref{thm:weight} gives $mx^{t-2}=O_t(n^{t+2})$. Substitution
gives $m^{t-1}=O_t(n^{5(t-1)-1})$, as claimed.
\end{proof}

\section{Small numbers of apices}\label{sec:small}

\paragraph{One apex.}
For $t=1$ each edge contributes $5/D(e)\ge5/n$ to
Theorem~\ref{thm:weight}, giving $\ex(n,F(1))\le n^2\binom n2$.
This suffices for the order of growth without using the exact
theorem of Frankl and F\"uredi.

For the lower bound take five parts of size $m=\lfloor n/5\rfloor$
and a perfect matching between the first two parts. Use all
transversals containing a matched pair. There are $m^4$ edges.
Suppose three of them form $F(1)$. The apex and the three centres
lie in four distinct parts, since any two occur together.
If the apex belongs to the matching, all three edges also share its
mate. Otherwise at least one centre belongs to the matching. The two
edges through this centre share the apex, the centre and its mate.
Both conclusions contradict the intersections in $F(1)$.

\paragraph{Two apices.}
The star consisting of all five-sets through a fixed vertex has
$\binom{n-1}4$ edges. It avoids $F(t)$ whenever $t\ge2$, since
the edges of $F(t)$ have empty total intersection. Together with
Corollary~\ref{cor:small}, this settles the second case.

\paragraph{A common feature of the remaining constructions.}
Index five vertex classes cyclically by $\mathbb Z/5\mathbb Z$.
Every edge meets each class once. We may assign the same set
of labels to different classes, but the labels within a class
must be distinct.

\begin{lemma}\label{lem:neighbours}
Let $G$ be a $5$-partite $5$-graph with cyclically indexed parts
and distinct labels within each part. In every copy of $F(t)$
with $t\ge1$ in $G$, the apices lie in a single part $i$. We can order the rows so that, in one
of the parts $i-1,i+1$, the first two rows have the same label
and the third has a different label. In the other neighbouring
part the first two labels differ.
\end{lemma}
\begin{proof}
One row determines the missing part $i$. The three centres occupy
different parts, since any two occur together. At least one of
the two neighbouring parts therefore contains a centre. Take the
two rows through it first. The third row misses this centre, and
the first two rows already meet at it, so they cannot also meet
in the other neighbouring part.
\end{proof}

\begin{proposition}\label{prop:conic}
For every prime power $q$ and positive integer $m\le q^2$, there is
an $F(3)$-free $5$-graph on $5m$ vertices with at least $m^5/q$ edges.
\end{proposition}

\begin{proof}
Let $k=\FF_q$. Choose $a\in k$ such that $-a$ is outside the image
of $u\mapsto u^2+u$. Such a choice is possible because $0$ and
$-1$ have the same image. Thus
\[
                     Q(x,y)=x^2+xy+ay^2
\]
vanishes only at the origin, as one sees by dividing by $y^2$
when $y\ne0$. In particular the restriction of $Q$ to any affine
line has degree two. This works also in characteristic two.

Give the $m$ vertices in each part distinct labels $s_i\in k^2$.
Colour the transversals by
\[
             \sum_i\big(Q(s_i)+s_i\cdot s_{i+1}\big)\in k
\]
and use the most frequent colour as the edge set. Fixing a row
outside part $i$, the required colour gives an equation for an
apex label $s$ of the form
\[
                 Q(s)+(s_{i-1}+s_{i+1})\cdot s=c .
\]
Take the first two rows in Lemma~\ref{lem:neighbours}. In their
equations, exactly one of the two neighbours changes. Subtraction
therefore puts $s$ on a line. Restricting either equation to this
line leaves a quadratic with nonzero leading coefficient, so at
most two apex labels are possible. This excludes $F(3)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:small}]
For $n\ge5$ put $m=\lfloor n/5\rfloor$ and take the smallest power of
two $q\ge2$ with $m\le q^2$. Then $q\le2\sqrt m$. Adding isolated
vertices to Proposition~\ref{prop:conic} gives
\[
                 \ex(n,F(3))\ge \tfrac12 m^{9/2}.
\]
Corollary~\ref{cor:small} supplies the matching upper bound.
\end{proof}

For the larger exponent we want $m$ of order $q^3$ while retaining
a fraction of order $1/q$ of the transversals. The new construction
uses all three rows. After eliminating one coordinate of the apex
label, we are left with two independent affine equations on a set of
order $q^2$ in six dimensions.

\section{Six points on a four-flat}\label{sec:surface}

Throughout, $k=\FF_q$ and $K=\FF_{q^6}$. View $K$ as an affine space
of dimension six over $k$. A four-flat is a translate of a
four-dimensional $k$-subspace. Define
\[
            N=q^2-q+1,\qquad D=\{x\in K^\times:x^N=1\}.
\]
Since $N(q+1)=q^3+1$, the cyclic group $K^\times$ contains exactly $N$
such elements.

For $q\ge4$ this bound is due to Pavese~\cite[Theorems~1.1(i),
4.7 and 5.2]{Pavese}. In his notation the section $H_2\cap O_2$
consists of the points $u(1,t)$ with $t^N=1$. In the affine chart
with first parameter one, the second parameter runs through $D$.
We give a direct proof by eliminating one conjugate. It works also
for $q=2,3$ and is the argument formalized in Lean.

\begin{theorem}\label{lem:surface}
For every prime power $q$, each affine four-flat in $\FF_{q^6}$
over $\FF_q$ meets the subgroup $D$ of order $q^2-q+1$ in at
most six points.
\end{theorem}

\begin{proof}
By nondegeneracy of the trace pairing, the two equations of the
flat can be written as
\[
       \operatorname{Tr}_{K/k}(cx)+a=0,\qquad
       \operatorname{Tr}_{K/k}(dx)+b=0 ,
\]
where $c,d\in K$ are linearly independent over $k$ and $a,b\in k$.
For $x\in D$ set $y=x^q$. The relation $x^{q^2}=y/x$ makes
the six successive conjugates of $x$ equal to
\[
           x,\quad y,\quad y/x,\quad 1/x,\quad 1/y,\quad x/y .
\]
Write $c_i=c^{q^i}$ and $d_i=d^{q^i}$, with indices modulo six.
Multiplying the first equation by $xy$ gives
$A(x)y^2+B(x)y+C(x)=0$, where
\[
 A=c_1 X+c_2,\qquad B=c_0 X^2+aX+c_3,\qquad
 C=c_5 X^2+c_4 X .
\]
Use $A',B',C'$ for the corresponding polynomials from $d,b$.
Eliminating $y$ shows that $x$ is a zero of
\begin{equation}\label{eq:res}
        (AC'-A'C)^2-(AB'-A'B)(BC'-B'C).
\end{equation}
Indeed, at a common solution $AC'-A'C=-(AB'-A'B)y$
and $BC'-B'C=(AB'-A'B)y^2$. These identities require no division.

The first term in~\eqref{eq:res} has degree at most six. The coefficient
of $X^7$ in the full expression is
\[
              -(c_1d_0-d_1c_0)(c_0d_5-d_0c_5).
\]
The first factor is nonzero since $c/d\notin k$, and the $q$th
power of the second factor is the first. Thus we have a polynomial
of degree seven. It vanishes at zero because $C(0)=C'(0)=0$.
At most six nonzero roots remain.
\end{proof}

For $q\ge5$, every set of $q^2-q+1$ points in $k^6$ has at least
six points on some four-flat. The underlying packing argument goes
back to Rao~\cite{Rao} and Bose~\cite{Bose} in 1947. See Ihringer
and Verstra\"ete~\cite[Theorem~1.1 and the preceding discussion]{IV}
for the attribution and the general bound, with $d=2$, $e=3$ and
$n=6$ here. We give the finite count.
Suppose all four-flats meet a set
of $M\ge6$ points in at most five points. Any six homogenized
columns $(1,x)$ are independent, since a dependence would put the
six points in an affine space of dimension at most four. The same
holds for any smaller number of columns, by extending the set to six.
All sums of three distinct columns with nonzero coefficients are
nonzero and different, apart from permutation. Indeed, an equality
between two sums gives a relation supported on at most six columns.
Consequently
\[
              \binom M3(q-1)^3\le q^7-1 .
\]
This gives $M=O(q^{4/3})$. For $M=N$ the inequality already fails
for $q\ge5$. Indeed, $N-2\ge3q^2/4$ and $q-1\ge4q/5$ suffice for
$q\ge6$, and $q=5$ follows by substitution.

\paragraph{Geometric background.}
The surface and its cyclic group are known.
Koshelev~\cite{Koshelev} and Blache et al.~\cite[\S4]{BC} study
the nonsplit degree-six del Pezzo surface of Picard rank one.
The proof of~\cite[Proposition~4.7]{BC} describes the torus
coordinates. In our notation the anticanonical coordinates on
this torus are the constant and the six Laurent monomials above.
The six trace coordinates are obtained by an invertible linear change
over $K$, using a $k$-basis of $K$ and its conjugates.

The six-point bound also follows from the Picard group computation
in~\cite[Proposition~4.3 and \S4.2]{BC}. The hyperplane class
generates the Picard group over $k$. Every nonzero effective
$k$-divisor has positive degree, so each rational hyperplane
section is irreducible over $k$. Two distinct hyperplanes give
distinct divisors in this complete embedding. They cannot share
a geometric component, since its Galois orbit would give a
common rational component. Their intersection has length six.
The calculation in Theorem~\ref{lem:surface} gives a direct proof
over the finite field.

\section{Two projections that separate the labels}\label{sec:proj}

Fix a linear isomorphism $v:K\to k^6$. For $q\ge8$ take $S=\{(v(p),z):p\in D,\ z\in k\}\subset k^7$.
We call $z$ the height. We need two projections that are each
injective on many labels and that, together with height, give
independent coordinates on the ambient space.

\begin{lemma}\label{lem:proj}
For any prime power $q\ge8$ and any choice of $v$ as above,
there are linear maps $L,R:k^7\to k^3$ for which $(L,R,z)$ is
an isomorphism and both $L$ and $R$ are injective on the same
subset $T\subset S$ of size at least $\lfloor q^3/4\rfloor$.
\end{lemma}
\begin{proof}
Identify $k^6$ linearly with $E^2$ for $E=\FF_{q^3}$. For uniformly
and independently chosen $u,w\in E$ take
\[
      L(a,b,z)=a+ub+wz,\qquad R(a,b,z)=L(a,b,z)+b .
\]
These maps have the required joint inverse, since $b=R-L$.
For any two distinct labels, equality under either specified
projection has probability at most $q^{-3}$. A difference of heights
determines $w$ once $u$ is given. With equal heights and different
$b$ the equality determines $u$. In the remaining case it is impossible.

Put $m=\lfloor q^3/4\rfloor$. Take any $2m$ labels of $S$, which
is possible since $|S|=q(q^2-q+1)\ge q^3/2$. The expected number
of unordered pairs colliding under at least one projection is at
most $2m(2m-1)/q^3\le m$. Choose maps with at most $m$ collisions
and delete one endpoint of each colliding pair.
\end{proof}

\section{The cyclic construction}\label{sec:large}

\begin{proposition}\label{prop:finite}
For any prime power $q\ge8$, positive integers $m\le q^3/4$ and
$h\le q$, there exists an $F(6h^3+1)$-free $5$-graph on $5m$ vertices
with at least
\[
            \left(1-\frac5{q-1}\right)\frac hq\,m^5
\]
edges.
\end{proposition}
\begin{proof}
Index five parts by $\mathbb Z/5\mathbb Z$ and label the $m$ vertices
of each part by distinct elements of $T$ from Lemma~\ref{lem:proj}. Labels can be reused in
different parts. For a transversal $(s_0,\ldots,s_4)$ put
\begin{equation*}
 \chi(s_0,\ldots,s_4)=\sum_i
       \big(\rho z_i+R(s_i)\cdot L(s_{i+1})\big)\in k ,
\end{equation*}
where $z_i$ is the height of $s_i$ and $\rho\in k^\times$.
For fixed labels outside part $i$, the colour as a function of the
variable $s=(u,z)$ in that part is a constant plus the linear form
\begin{equation}\label{eq:row}
  \lambda(s)=R(s_{i-1})\cdot L(s)+L(s_{i+1})\cdot R(s)+\rho z .
\end{equation}
In the original coordinates write $\lambda(s)=\ell(u)+\alpha z$.
Here $\alpha$ depends only on $s_{i-1},s_{i+1}$ and $\rho$.
The coefficient $\alpha$ need not equal $\rho$, because both projections
can depend on height.

Discard a transversal if $\alpha=0$ at any of the five parts. For each
transversal and part this forbids at most one value of $\rho$, so we
can choose a single $\rho\ne0$ that retains at least
$(1-5/(q-1))m^5$ transversals. Use as edges the retained transversals
of the $h$ most frequent colours. Averaging gives the required count.

Suppose that three rows of a loose triangle have common apices.
Order them by Lemma~\ref{lem:neighbours}, writing $i$ for the apex
part. The three forms $\lambda_1,\lambda_2,\lambda_3$ of~\eqref{eq:row} are
linearly independent. Indeed, in the coordinates $(L,R,z)$ the
last coefficient is the same nonzero $\rho$, so the coefficients
of any relation sum to zero. In the block corresponding to the
shared centre, the first two coefficient vectors agree and the
third differs by injectivity of the relevant projection. This forces
the third coefficient of the relation to be zero. The other block
then forces the first two coefficients to vanish as well.

Finally fix one of the $h^3$ ordered triples of colours. In the
original coordinates the three equations become
\[
               z=\frac{c_j-\ell_j(v(p))}{\alpha_j},
                   \qquad j=1,2,3 ,
\]
where the constants absorb the terms from the other four parts.
All $\alpha_j$ are nonzero because each row occurs in a retained
edge. The linear parts of the two differences with the first
right-hand side are independent. Otherwise the same relation
between $\lambda_2/\alpha_2-\lambda_1/\alpha_1$ and
$\lambda_3/\alpha_3-\lambda_1/\alpha_1$ would hold on all of $k^7$,
as the height terms cancel. Theorem~\ref{lem:surface} permits at most
six values of $p$, each determining $z$. Since the apex labels are
distinct, there are at most $6h^3$ common apices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to prove the lower bound. Suppose first that $n\ge1728$. Take the smallest power of two $q$
with $q^3\ge n$, so $q\ge16$ and $q\le2n^{1/3}$. Set
\[
 m=\lfloor n/5\rfloor,\qquad h=\left\lfloor((t-1)/6)^{1/3}\right\rfloor .
\]
Then $1\le h\le q$ and $6h^3+1\le t\le6(h+1)^3\le48h^3$.
Use Proposition~\ref{prop:finite} and add $n-5m$ isolated vertices.
Since $m\ge (99/100)n/5$ and $48^{1/3}<25/6$, the edge count
divided by $t^{1/3}n^{14/3}$ is at least
\[
       \frac23\cdot\frac{3}{25}\cdot\left(\frac{99}{500}\right)^5
           >\frac1{48000}.
\]

For $7\le n<1728$ take all five-sets through one vertex.
The edges of $F(t)$ have empty total intersection for $t\ge2$.
This star has $\binom{n-1}{4}\ge n^5/48000$ edges, which suffices
since $t\le n$. For $7\le n\le10$ this is direct. For $11\le n\le1727$
use $\prod_{j=1}^4(1-j/n)\ge1-10/n$ and
$n^2\le2000(n-10)$, the latter by convexity and the two endpoints.
\end{proof}

\paragraph{Scope.}
The six-point bound controls all affine subspaces of codimension two
in the six base coordinates. The proof only needs the subspaces
arising from three rows. It gives no obstruction to a construction
with fewer apices.

\paragraph{Formal verification.}
The accompanying Lean~4.34.1 files prove finite bounds implying both
main theorems. In the namespace \texttt{Apex.Small}, the declarations
\texttt{one}, \texttt{two} and \texttt{three} give two-sided bounds
for all $n\ge5$, and \texttt{weighted} proves the common-link
inequality. The declaration \texttt{Apex.Seven.bounds} gives both
inequalities of Theorem~\ref{thm:main}. The construction uses the
trace calculation, with no assumption from algebraic geometry.
The historical comparisons and the alternative geometric explanation
are outside the formalization.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}